\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\UseMicrotypeSet[expansion]{basictext}
\usepackage[a4paper,margin=28mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{xcolor,booktabs,enumitem}
\definecolor{blue}{HTML}{174965}
\definecolor{teal}{HTML}{006862}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=teal,urlcolor=blue,
 bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,
 pdftitle={Short Reeb orbits for nearby contact forms on contact 5-manifolds},
 pdfsubject={Short contractible orbits and the topology of approximation},
 pdfauthor={Wolfgang Schmaltz},pdfdisplaydoctitle=true]{hyperref}
\usepackage{bookmark}

\setlist{leftmargin=*,itemsep=3pt,topsep=5pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},ref=\textup{(\roman*)}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\mathrm d}

\newcommand{\cA}{\mathcal A}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\forms}{\mathcal F}
\newcommand{\orb}{\mathcal O}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\id}{\mathrm{id}}

\title[Short Reeb orbits on contact 5-manifolds]{Short Reeb orbits for nearby contact forms\\
on contact 5-manifolds}
\author[W. Schmaltz]{Wolfgang Schmaltz}
\dedicatory{Uniform density and variation of the contact structure}
\date{17 December 2026}

\begin{document}
\begin{abstract}
On a closed cooriented contact five-manifold, fix $T>0$. The smooth
supporting forms with a contractible Reeb traversal of period less
than $T$ contain a relatively $C^0$-open dense set. One can approximate
any supporting form by a single sequence in this set, changing it
inside any prescribed nonempty open set, with convergence in every
$C^{0,\sigma}$, $0<\sigma<1$, and every $W^{1,p}$, $1\le p<\infty$.
A uniform ball of multipliers also works for all sufficiently close
contact structures.

We first deduce this result from Kerman's theorem on rigid
constellations by isolating a shortest orbit. A second proof uses
a pointed disk in the symplectization and gives an explicit
test independent of spectral gaps. At action scale $d$, three
pointwise inequalities force a period at most $13d/6$. For the
forms we construct with relative bump height $4\delta$, the test
holds on a logarithmic uniform ball of radius $\delta/4$. When
the form is unchanged near the boundary of the flow box, we
obtain a trajectory inside it with period in $[d,2.08d]$.
Neither proof requires a filling.
\end{abstract}
\maketitle
\tableofcontents

\bigskip
\noindent\textit{Scope.}
Theorem~\ref{thm:main} concerns forms defining a fixed contact
structure. In both proofs the traversal is contractible in the
contact manifold itself and hence in every filling.
Corollaries~\ref{cor:nearby} and~\ref{cor:sequence}
allow the contact structure to vary. Section~\ref{sec:limits}
explains why the estimates do not give an orbit for the prescribed
form. The account of AI usage begins on page~\pageref{sec:ai}.
External mathematical review is pending.

\clearpage
\section*{Motivation and proof sketch}

Fix a contact form $\alpha$ and $T>0$. Can we change $\alpha$
slightly in a ball so that \emph{every} sufficiently small uniform
perturbation through forms with the same kernel has a contractible
closed orbit of period less than $T$? The orbit may depend on the
perturbation.

\paragraph{Which orbit should one follow?}
Insert a short nondegenerate orbit inside a Darboux ball. Other
orbits created in the process may be faster. All sufficiently
short ones stay in the ball, so we may choose the fastest and
isolate it by a further small perturbation. Kerman's theorem
\cite[Theorem~1.12]{KermanRigid} then gives a uniform neighborhood.
Its size depends on the gap to the next period. To certify a radius
from the values of the form alone we use a different argument.

\paragraph{A torus and two energy bounds.}
In the symplectization with primitive $r\alpha$, place a
Lagrangian torus $L$ just inside $r=1$. Arrange that the
integrals of the primitive around loops in $L$ belong to $d\Z$,
where $d>0$ is small. Every nonconstant holomorphic disk with
boundary on $L$ then has area at least $d$.

Rotate one complex coordinate, displace a disk in that coordinate
and undo the rotation in the displaced coordinates. The resulting
commutator is a Hamiltonian loop. Its generator is the difference
of two planar actions. The chart inequalities make this difference
negative on $L$ and strictly less than $d$ throughout $r\le1$.
Contracting the loop can cost more. Write $B>d$ for an upper bound
on the generators during the whole contraction.

\paragraph{Why a long annulus helps.}
Impose one boundary point on a parametrized disk in the constant
relative class. At one end of a deformation the negative sign on
$L$ would force negative energy. At the other there is exactly
one regular solution, the constant disk. A compact family with
these ends is impossible by parity.

The difficulty is that the bound $B$ would still allow a disk
bubble. Insert a long annulus with radial Hamiltonian $h(r)$
between the contraction and the boundary. If the boundary region
can spend $d$, a circle far along the annulus has small error in
Hamilton's equation and action $A$ satisfying
\[
             d\ \le\ A+h(r)\ \le\ B
\]
in the limit. The quantity in the middle is $r$ times a Reeb
period. The radial transition is placed arbitrarily close to
$r=1$. The upper bound follows by lowering the outer value of
$h$ by exactly the amount allowed for the work of the switch.
This is the calculation of Lemma~\ref{lem:slice}.

There is one other way to lose compactness. A disk can run down
the negative end. A level circle there measures Reeb time, and
Stokes' theorem at a fixed higher level bounds that time.
Averaging over logarithmic height gives a circle with small
transverse error. This gives another route to a contractible
trajectory. It is the reason we can work without a filling.

\paragraph{Why the perturbations are small.}
In a chart around a transverse circle, first flatten the
coefficient of the form on a shrinking tube. Then raise it in a
much thinner region around a product torus. The height of the
second change tends to zero faster than any power of the tube
radius. Its derivative can be large, but only on a set of
correspondingly small volume. The estimates in
\S\ref{sec:install} account for the range of exponents in the
theorem. The strict inequalities persist on a uniform ball
chosen \emph{after} the change.

One can see the problem with a direct limiting argument already
in the Reeb equations. If $\beta=f\alpha$, then
\[
 R_\beta=f^{-1}R_\alpha+Z,\qquad
 Z\in\xi,\qquad
 \left.\iota_Z\dd\alpha\right|_\xi=f^{-2}\dd f|_\xi .
\]
The uniform ball gives no bound on $\dd f$. In particular it need
not control the direction of the Reeb field.

\clearpage
\section*{Context}\label{sec:context}

\subsection*{Which form carries the orbit?}
Rabinowitz's work on star-shaped energy surfaces \cite{Rabinowitz}
and Weinstein's theorem for convex Hamiltonian systems
\cite{WeinsteinConvex} led to the question of existence on
hypersurfaces of contact type \cite{Weinstein}. Viterbo proved
existence for compact hypersurfaces of contact type in Euclidean
space \cite{Viterbo}. In dimension three Hofer's work
\cite{Hofer} introduced the use of holomorphic curves in the
symplectization, and Taubes \cite{Taubes} proved the conjecture
for every closed contact three-manifold.

Our starting question was whether a strong filling suffices in
contact dimension five. Several higher-dimensional results
illustrate what it means to prescribe the form. Albers and
Hofer use a \emph{plastikstufe} \cite{AH}. D\"orner, Geiges and
Zehmisch use an open book whose binding embeds as a hypersurface
of restricted contact type in a subcritical Stein manifold
\cite[Theorem~1]{DGZ}. Acu studies iterated planar open books
\cite{Acu}. In each case the geometric hypothesis is on the
contact structure. One may then specify any positive defining form.
In Theorem~\ref{thm:main} we are free to change the form, but
must then obtain the same period bound
throughout a uniform neighborhood.

\subsection*{A local change and the return through the exterior}
The first experiments sought aperiodic examples. Kerman constructed
Hamiltonian plugs \cite{Kerman}. Geiges, R\"ottgen and Zehmisch
constructed a contact form on $\R^5$ equal to the standard one
outside a compact set, with a trapped trajectory and no periodic
trajectory \cite{GRZtrap}. They obtained a Hamiltonian plug by
doubling a Reeb trap \cite{GRZplug}. For a closed contact manifold
one also has to understand how an exiting trajectory returns to the
chart. We eventually used this observation in the opposite direction
in Proposition~\ref{prop:local}. An unchanged collar lets us extend
the chart so far that an orbit of the required period cannot leave
and return.

The ProofAtlas discussion \cite{Atlas} suggested examining
nonlinear holonomy on torus bundles. We used this as a source
of examples and began to track the winding of a closed orbit.
The distinction is visible already on the flat unit cosphere of
$\T^3$. Every nonconstant closed geodesic on the base has nonzero
lattice displacement.
The cotangent Floer calculations of Abbondandolo and Schwarz
\cite{AS} and Weber \cite{Weber} explain the usefulness of
separating free homotopy classes. In our extension of the chart,
a \emph{contractible} orbit must encounter the change.

We also tried to close a near return by altering a single passage
through a box. The return-time formula for contact volume in Abbondandolo,
Lange and Mazzucchelli \cite[Lemma~3.5]{ALM} and Hutchings' mean action
theorem for area-preserving disk maps \cite[Theorem~1.2]{Hutchings}
suggested measuring the average change in travel time. In our
problem the section is four-dimensional and the return map may
be only partially defined. Recurrence alone gives no uniform
bound on the times of returns to shrinking sections.

\subsection*{Closing lemmas and the topology of approximation}
The Hamiltonian closing lemma of Pugh and Robinson \cite{PR}
leads to density of the union of closed orbits for a $C^2$-generic
contact form in any dimension, as explained by Irie
\cite[after Theorem~1.5]{Irie}. In dimension three Irie proved
the $C^\infty$-generic density theorem \cite[Theorem~1.1]{IrieDense}
using the volume asymptotics of Cristofaro-Gardiner, Hutchings
and Ramos \cite{ECH}. The strong closing property asks for a
closed orbit meeting the support of a perturbation at some
parameter along a prescribed one-sided deformation. See
Irie \cite[Theorem~1.5]{Irie} in dimension three and Chaidez,
Datta, Prasad and Tanny \cite[Theorem~6]{CDPT} for ellipsoids
in all dimensions.

Here the dense set is a set of \emph{forms}. We fix $T$ in
advance, and every form in the resulting open set has a
contractible traversal of period less than $T$. The freedom to
support our change in a prescribed open set does not localize
the orbits of arbitrary subsequent perturbations. For another
use of the uniform distance on contact forms, see the stability
results of Alves, Dahinden, Meiwes and Pirnapasov \cite{ADMP}
for topological entropy in dimension three.

\subsection*{Which periods can be detected after rescaling?}
Kerman \cite[Theorem~1.19]{KermanRigid} proved that for any free
homotopy class and any $\epsilon,T>0$ there is a multiplier $f$
with $\min f=1$, $\max f<1+\epsilon$ for which $f\alpha$ has an
orbit in that class of period less than $T$. Taking the trivial
class already gives uniform density of forms with short
contractible orbits. We ask in addition for a whole uniform
neighborhood and for approximation in stronger norms by changes
supported in a prescribed open set.

A second theorem of Kerman \cite[Theorem~1.12]{KermanRigid}
controls a collection of simple orbits under rescaling. If
$m=\min f$ and $M=\max f$, constant rescalings between $m$ and
$M$ carry a period $P$ through $[mP,MP]$. Even to separate
this interval from those of two periods $P_-<P<P_+$ requires
$MP_-<mP$ and $MP<mP_+$. Our first construction arranged
irrational normal rotations along a short transverse circle in
a Darboux ball. Other orbits created at the same time could
make either gap very small.

For Theorem~\ref{thm:main} we can change which orbit we follow.
The local nondegeneracy theorem of Albers, Bramham and Wendl
\cite[Theorem~A.1]{ABW} lets us isolate the shortest orbits.
After separating ties, the minimum gives a rigid constellation
of rank one. Any positive gap above it suffices for a uniform
neighborhood. This observation gives the first proof in
\S\ref{sec:main}. The disk argument gives a radius for the
explicit forms of \S\ref{sec:install} without determining any
neighboring period.

The geometry of this attempt came from Geiges' account of the
contact neighborhood theorem \cite[Theorem~2.5.15 and Example~2.5.16]{GeigesBook}
and the twisted embeddings of Eliashberg, Kim and Polterovich
\cite[Proposition~1.24]{EKP}. The iteration properties of the mean
index in Ginzburg and G\"urel \cite[\S2]{GGindex} suggested
distinguishing traversals by mean index divided by period,
a ratio unchanged under iteration
with compatible trivializations. In \S\ref{sec:install} explicit
coordinates suffice, and disjoint boxes distinguish the simple
orbits at the constructed form.

\subsection*{Births, deaths and the location of a cancellation}
The comparison problem led us to symplectic homology
\cite{FH,CFH} and Viterbo's transfer map \cite{ViterboTransfer}.
The exact sequences of Cieliebak and Oancea \cite{CO} and Gutt's
collar comparison \cite[Lemmas~4.15--4.16]{Gutt} suggested keeping
two finite slopes in place of passing at once to a direct limit.
A class may appear at one slope and disappear at another. Its
entire contribution can then be invisible in the limit.

Hermann's capacity \cite{Hermann} measures the disappearance of
a fundamental class in the action filtration, as discussed by
Irie \cite[\S1.1]{IrieCapacity}. Stojisavljevi\'c and Zhang
\cite{SZ} use multiplicative comparisons of filtrations for
cotangent domains. Our parameter was the speed of a Reeb
isotopy at infinity. The maximum principles of Merry and
Uljarevi\'c \cite{MU}, Cant's persistence modules and continuation
maps \cite{CantBarcode,Cant}, and the appearance and disappearance
invariants of Djordjevi\'c, Uljarevi\'c and Zhang
\cite{DUZ} informed this choice. These works have their own
hypotheses on the completion. For example, \cite{DUZ} assumes
weak$^+$ monotonicity.

To study a single change of slope we used McLean and Ritter's
radial filtration \cite[Theorem~6.2 and Appendix~E]{MR} as a
model, together with the clean intersection calculation of
Po\'zniak \cite{Pozniak}, its periodic orbit formulation in
Biran, Polterovich and Salamon \cite[Theorems~5.2.2 and~5.2.5]{BPS}
and the Morse--Bott description of Bourgeois and Oancea
\cite{BOauto}. The relevant algebra is elementary. For chain
complexes $C_-\subset C_+$ with finite-dimensional total homology
over a field, write $F$ for the induced map. The long exact
sequence gives
\[
  0\longrightarrow\operatorname{coker}F_k
    \longrightarrow H_k(C_+/C_-)
    \longrightarrow\ker F_{k-1}\longrightarrow0 .
\]
Thus one birth and one death contribute two to the total
dimension of the quotient homology even though the dimensions
before and after the crossing agree.

The filtered algebra of Usher and Zhang \cite{UZ} and the matching
theorem of Bauer and Lesnick \cite{BauerLesnick} led us to ask
which births and deaths belong to the same interval. A geometric
question remained. Where does a cylinder realizing a cancellation
travel? For a nondegenerate boundary form and two Liouville fillings
with vanishing first Chern classes, Fender, Lee and Sohn
\cite[Proposition~4.5]{FLS} identify the sufficiently short bars
with positive birth. The length bound comes from the cost of
crossing an annulus \cite[Lemma~1]{Oancea}. The no-escape
argument of Abouzaid and Seidel \cite[Lemma~7.2]{AbSe} provided
another way to test whether a curve can leave a region on
which the data are fixed.

\subsection*{From a marked cylinder to a single disk}
Lazarev's stacking construction \cite{Lazarev} and the Weinstein
cobordism of Casals, Murphy and Presas \cite[Proposition~8.5]{CMP}
led us to compare different fillings of a common boundary.
A difference between two counts made in the compact pieces
does not by itself locate a curve crossing the collar. Conversely,
if both ends of a cylinder lie outside the filling, it might
stay entirely in the common exterior. We sought a single curve
forced to visit both regions.

One way to locate a curve is to prescribe a point on it.
The point constraints on punctured curves in \cite{CDPT}, the ellipsoidal
counts of Mikhalkin and Siegel \cite{MS} and the marked Floer
cylinders in Siegel's bulk deformation \cite[\S4.2]{Siegel}
suggested testing which curves visit a given region before
summing their contributions. Keeping track of an incidence
through continuation also brings in transversality for
Floer trajectories \cite{FHS} and homotopies of continuation
maps \cite[\S\S3.4--3.5]{BDHO}. Counts made at different
Hamiltonians must be evaluated on corresponding classes if
they are to be compared.

The decisive model was the half-infinite cylinder of Cant and
Zhang \cite[\S2.2, Proposition~19]{CZ}. They constrain its
boundary to a Lagrangian and a boundary point to a specified
point on that Lagrangian. Their count takes the value one on
a cycle representing the unit under the Piunikhin--Salamon--Schwarz
map \cite{PSS}. We initially tried to distinguish several
windings on a torus using this one class. For existence alone
there is a simpler way to obtain an odd count. Close the end
of the domain, fix the parametrization and use the component
of the constant disk. With the point fixed, the constant disk
itself supplies the single regular solution at one endpoint.

Gromov's disk argument \cite{Gromov}, Chekanov's energy estimate
\cite{ChekanovEnergy} and Tonnelier's exposition \cite{Tonnelier}
suggest comparing the energy of the deformation with the smallest
area of a bubble. The work of Akveld and Salamon
\cite{AkveldSalamon} relates Hamiltonian loops of Lagrangians
to holomorphic sections over a disk. Alizadeh, Atallah and Cant
\cite[\S2.5]{AAC} use a Lagrangian to deform the pair-of-pants
product under an energy bound. In our problem the cost of the
contraction can exceed the threshold $d$ for a boundary bubble.
The long annulus in Lemma~\ref{lem:slice} controls the portion
of the energy that can reach the boundary.
The analytic inputs in \S\ref{sec:compact} include the disk
index formula \cite[Theorem~5.5]{AkveldSalamon} and convergence
up to a totally real boundary \cite[\S2.5]{FZ}.
In a nonexact filling the analysis also led us to localized
transversality for simple spheres \cite[\S4]{WendlCurves}.
Here the global primitive excludes nonconstant sphere bubbles
by Stokes' theorem.

\subsection*{What happens at the negative end}
For a hypersurface in a closed symplectic manifold, one can
sometimes force a crossing by imposing incidence conditions
on opposite sides. The work of Hofer and Viterbo \cite{HV}
on holomorphic spheres and of Liu and Tian \cite{LT} on
Gromov--Witten invariants led us to this question. Lu's capacity
estimates \cite{Lu} and Wendl's separation theorem
\cite[Corollary~1.2]{Wendl} give the Weinstein conjecture for
contact-type hypersurfaces in closed uniruled symplectic
manifolds. Here we can dispense with a closed ambient manifold.
The marked point on the boundary of the disk stays on the torus. If an interior
point goes far down the cone, the connected disk necessarily
meets every intervening level.

Hofer's symplectization method \cite{Hofer}, symplectic field
theory \cite{EGH} and the splitting theorem of Bourgeois,
Eliashberg, Hofer, Wysocki and Zehnder \cite[\S10]{BEHWZ}
suggested looking for a periodic orbit along a long neck.
Prasad \cite[Proposition~2.1]{Prasad} obtains an orbit from
bounded slice energy along an unbounded sequence of nonempty
levels of a proper pseudoholomorphic curve of finite transverse
energy. Lemma~\ref{lem:escape} uses circles on a sequence of
finite disks. Stokes' theorem on a whole sublevel gives the
explicit time bound $B/r_0$.
Projection of the disk enclosed by a level circle retains
contractibility in $Y$.

\clearpage
\subsection*{Why use a product torus?}
Mohnke's suspension construction \cite{Mohnke} and the chord
estimates of Bro\'ci\'c and Cant \cite{BCant} led us to ask how
long a set can move under a Reeb flow without meeting itself.
A chord can have distinct endpoints. For a closed orbit we
needed an additional argument. The order on contact
transformations introduced by Eliashberg and Polterovich
\cite{EP} and the non-orderability criterion of Albers, Fuchs
and Merry \cite{AFM} suggested looking at the sign of a generator
along a loop. The loop in \eqref{eq:comm} acts on the
symplectization. Its sign is prescribed only on the marked
torus, and the estimate on the rest of $\{r\le1\}$ is one-sided.

In trying to place such a torus, we first allowed deformations
in all three angle variables. In a cotangent chart, translation
of the momenta by a constant covector can remove the Liouville
class when projection to the base torus induces an isomorphism
on first real cohomology. The graph selector of Amorim, Oh and
Oliveira dos Santos \cite[Theorem~1.2]{AOO} then gives a
Lipschitz function whose differential selects a point of the
translated Lagrangian almost everywhere. Its differential has
mean zero. This gave a way of testing proposed bounds on the
original momenta. For the product torus the three primitive
periods are visible directly. In the notation of \S\ref{sec:box}
they are $(J_*,d,d)=(md,d,d)$ for a positive integer $m$.
The integral on
every loop therefore belongs to $d\Z$. The same lower bound on
positive disk area works in the full cone and in any exact
completion with matching primitive.

\subsection*{From a tangency to three strict inequalities}
In an earlier model we used the contactomorphism from a
punctured sphere to contact Euclidean space
\cite[Proposition~2.13]{Geiges}. We tried to separate the
torus from the region where we had to cut off the planar motion.
If the two sets touch, one has to analyze the Reeb flow along
the set of tangencies. A neighborhood obtained by following
a nondegenerate return map then requires control of derivatives.

For a density theorem we can change the form first. Write $g$
for its coefficient in the transverse chart and $p,i$ for the
two planar areas. The cone coordinate $J=rg$ converts $r\le1$
into $J\le g$. Raising $g$ near $p=i=1/m$ puts the torus
strictly inside this sublevel. Keeping $g$ low away from the
torus ensures that, on the support in this sublevel, the
cutoff is identically one wherever the planar action $I=Ji$
is at least $d$. There we can use the full planar displacement.
At the remaining points of the support in the sublevel, the
generator is at most $I<d$. The resulting test \eqref{eq:box}
involves only values of $g$.

For the planar displacement we use Moser's method \cite{Moser}
as described by Cannas da Silva \cite[\S7.2]{CdS}.
Lemma~\ref{lem:planar} adjusts the primitive so that the correcting
flow preserves the bounding circle setwise. The two
successive changes in \S\ref{sec:install} occur on different
scales. The first flattens the coefficient with bounded first
derivatives on shrinking support. The second has a large
derivative on a much smaller set. This is the source of the simultaneous H\"older and
Sobolev estimates \eqref{eq:first}--\eqref{eq:gradient}.

\subsection*{Two limits}
Sa\u{g}lam's constructions of forms with large systolic ratios
and long return times \cite{Saglam,SaglamReturn} prompted us
to ask what can happen to the shortest period in a limit. In
dimension five,
\[
  (f\alpha)\wedge(\dd(f\alpha))^2
                  =f^3\alpha\wedge(\dd\alpha)^2 .
\]
Along our sequence the volume therefore converges to the
original volume while the cube of the shortest period divided
by the volume tends to zero. Proposition~\ref{prop:floor}
rules out $C^1$ convergence of these forms.

Gray stability \cite{Gray,Geiges} allows a different limit.
We estimate the displacement and conformal factor of the isotopy
in \S\ref{sec:gray}. The plane fields can then converge smoothly
while the selected forms converge in the weaker norms of
Theorem~\ref{thm:main}. For each fixed $T$ a common uniform
ball of multipliers works for all sufficiently close plane fields.

\clearpage
\section{Short periods near a prescribed form}\label{sec:main}

Let $Y$ be a closed connected smooth five-manifold with a cooriented
contact structure $\xi$. Write $\forms(\xi)$ for the smooth positive
defining forms. For $\alpha\in\forms(\xi)$ the Reeb vector field is
determined by $\alpha(R_\alpha)=1$ and
$\iota_{R_\alpha}\dd\alpha=0$. A traversal of period $P>0$ is a
solution $\dot y=R_\alpha(y)$ on $\R/P\Z$. We allow multiple covers
and specify contractibility of the parametrized loop. Its simple
root has period at most $P$ and need not have the same free
homotopy class.

Fix a smooth metric and a finite atlas for the norms. On
$\forms(\xi)$ the uniform topology is also induced by
\[
         d_0(\alpha,\beta)=\|\log(\beta/\alpha)\|_\infty .
\]
All topologies below are relative to smooth forms. Convergence of
a multiplier to one in the stated norms is equivalent to convergence
of its product with a fixed form to that form.

\begin{theorem}[Uniformly open sets with short orbits]\label{thm:main}
For $T>0$ let $\orb_T$ be the relative $C^0$ interior in
$\forms(\xi)$ of the set of forms admitting a contractible Reeb
traversal in $Y$ of period less than $T$. Then $\orb_T$ is dense.
For any $\alpha\in\forms(\xi)$ and any nonempty open $U\subset Y$,
there are $\beta_m\in\orb_T$, equal to $\alpha$ off a compact
subset of $U$, such that the same sequence satisfies
\[
 \beta_m\longrightarrow\alpha
 \quad\text{in } C^{0,\sigma}\quad(0<\sigma<1),
 \qquad
 \beta_m\longrightarrow\alpha
 \quad\text{in } W^{1,p}\quad(1\le p<\infty).
\]
In particular, on a strongly fillable contact five-manifold the
traversal is contractible in every filling.
\end{theorem}

The construction also gives periods tending to zero along this
sequence. A strong filling is a compact symplectic manifold with
outward pointing Liouville field near the boundary inducing the
given cooriented contact structure. The last assertion uses only
the inclusion of $Y$ into the filling.

\begin{corollary}[Nearby contact structures]\label{cor:nearby}
Fix $\alpha\in\forms(\xi)$, $T>0$ and a nonempty open
$U\subset Y$. For a cooriented contact
structure $\eta$ close to $\xi$, let $\lambda_\eta$ be its unique
positive defining form with $\lambda_\eta(R_\alpha)=1$. Prescribe
a tolerance in each of finitely many norms of Theorem~\ref{thm:main}.
There is a smooth $g>0$ within these tolerances of one, with $g=1$
off $U$, for which there exist a $C^1$ neighborhood $\mathcal U$
of $\xi$ among smooth contact structures and $\epsilon>0$ such that
\begin{equation}\label{eq:product}
 \eta\in\mathcal U,\qquad
 \|\log(f/g)\|_\infty<\epsilon
 \quad\Longrightarrow\quad
 f\lambda_\eta\ \text{has a contractible traversal of period }<T
\end{equation}
for every smooth $f>0$. If $\xi$ is strongly fillable, every
structure in $\mathcal U$ is strongly fillable.
\end{corollary}

We first prove Theorem~\ref{thm:main} using the gap above a least
period. Sections~\ref{sec:disk}--\ref{sec:install} give an independent
proof. The test of Proposition~\ref{prop:box} gives the bound
$13d/6$ from three inequalities on the values of a coefficient.
For the explicit centers, \S\ref{sec:limits} gives a radius
$\delta/4$ in $d_0$. With a fixed outer collar,
Proposition~\ref{prop:local} locates a traversal of period in
$[d,2.08d]$ inside the flow box. Either proof of density suffices
for the corollaries in \S\ref{sec:gray}.

\subsection{A proof using the shortest orbit}\label{sec:fast}

We use the following consequence of Kerman's theorem.
Nondegeneracy means that the linearized return map on the
contact hyperplane has no eigenvalue one.

\begin{lemma}\label{lem:fast}
Suppose the least period $P$ of $\beta$ is attained by a unique
orbit up to time shift, and this orbit is contractible and
nondegenerate. Let $P^+$ be the next period of $\beta$. If a
smooth $f>0$ satisfies
\[
           \frac{\max f}{\min f}<\min\{P^+/P,2\},
\]
then $f\beta$ has a contractible traversal of period in
$[P\min f,P\max f]$.
\end{lemma}
\begin{proof}
The minimizing orbit is simple. Nondegeneracy isolates it on
a transverse section. From any sequence of periods decreasing
to $P$ we could extract converging starting points. The limit
would lie on the minimizing orbit, contradicting isolation of
its return on the section. The double
traversal and closedness of the period spectrum in compact
positive intervals thus give $P<P^+\le 2P$.

Take the trivial free homotopy class and cutoff $P$ in
\cite[Definition~1.8]{KermanRigid}. Both the class minimum and
the global minimum are $P$. The only orbit family is simple,
the gap above it is positive and $P<P+P$. This is a rigid
constellation. It has rank one, since the complex of
\cite[\S2.7.1 and Proposition~2.25]{KermanRigid} has one
generator over $\F_2$ for this family and its square-zero
differential vanishes.

The next period in the trivial class is at least $P^+$, so
the displayed inequality implies the pinching condition
of \cite[Theorem~1.12]{KermanRigid}. That theorem assumes
nondegeneracy of the target orbits in the specified class and
interval. If the interval contained no such orbit, the
assumption would hold vacuously and the rank bound would give
at least one. This proves existence for every $f$ as stated.
\end{proof}

In particular, if $P<T$, any $\epsilon>0$ with
\begin{equation}\label{eq:gap-radius}
 e^{2\epsilon}<\min\{P^+/P,2\},\qquad e^\epsilon P<T
\end{equation}
gives a $d_0$-ball about $\beta$ of radius $\epsilon$ contained
in $\orb_T$. No lower bound on $P^+-P$ uniform in $\beta$ is
needed.

\subsection{Coordinates around a transverse circle}\label{sec:circle}

Write $\lambda_0(x+\mathrm i y)=(x\,\dd y-y\,\dd x)/2$ and
measure angles in turns, in $\T=\R/\Z$.
Fix $\alpha\in\forms(\xi)$ and a nonempty open set $U\subset Y$.
By the Darboux theorem for contact forms
\cite[Theorem~2.24]{Geiges}, choose a strict chart compactly
contained in $U$ with
\[
           \alpha=\dd z+\lambda_0(u)+\lambda_0(w_0),
           \qquad (z,u,w_0)\in\R\times\C^2 .
\]
Take a small circle $\pi|u|^2=c>0$, $z=w_0=0$ in this chart.
Near the entire circle put
\[
 q=\frac1{\pi|u|^2},\quad x=q-\frac1c,\quad
 v=x+\mathrm i z,\quad w=\sqrt q\,w_0,\quad
 \phi=\frac{\arg u}{2\pi}+\left(\frac1c+\frac x2\right)z .
\]
These are coordinates since $v$ gives $q,z$, then $\phi$ gives
the angle of $u$ and $w$ determines $w_0$.
Since
\[
 \dd\left(\left(\frac1c+\frac x2\right)z\right)
           +\lambda_0(v)=q\,\dd z,\qquad
 \lambda_0(\sqrt q\,w_0)=q\lambda_0(w_0),
\]
in these coordinates $\alpha=g_0(\dd\phi+\lambda_0(v)+\lambda_0(w))$
with $g_0=1/q$. In particular $g_0=c$ on the central circle.

Put $p=\pi|v|^2$, $i=\pi|w|^2$. The first proof lets $c$ tend
to zero. In the disk proof we keep this chart and $c$ fixed.

\subsection{Producing the minimum by a local change}

\begin{proof}[First proof of Theorem~\ref{thm:main}]
Choose concentric open balls $V\Subset W\Subset Q\Subset U$
in the strict Darboux chart, centered at the origin. Fix
$\tau>0$ below the period floor of $\alpha$ and small enough that
\[
 \tau\sup_Y |R_\alpha|<
 \min\{\operatorname{dist}(\overline V,Y\setminus W),
       \operatorname{dist}(\overline W,Y\setminus Q)\}.
\]
The flow box argument in Proposition~\ref{prop:floor} gives
such a floor. For a form equal to $\alpha$ off $V$, any orbit
of period below $\tau$ must meet $V$ and stay in $W$. Otherwise
it either follows the original flow throughout or crosses the
unchanged region between the two boundaries. The same assertion
holds with $W,Q$ in place of $V,W$.

Choose $c$ with $4c<\min\{T,\tau\}$ so that the circle of
\S\ref{sec:circle} lies in $V$. Near that circle replace $g_0$ by
\[
        g_*=\frac{c}{1+b_1p+b_2i},
        \qquad b_1,b_2>0\ \text{irrational}.
\]
If $X_1,X_2$ generate one turn per unit time in the two normal
planes, the new Reeb field there is
$c^{-1}(\partial_\phi+b_1X_1+b_2X_2)$. Indeed the form is
invariant under this field and evaluates to one on it. The
central orbit has period $c$ and transverse return eigenvalues
$e^{\pm 2\pi\mathrm i b_j}$, so it is nondegenerate.

Use a smooth cutoff in $|(v,w)|/\rho$, equal to one near zero
and zero for $|(v,w)|\ge\rho$, with the tube contained in $V$.
For fixed $c$ the difference $g_*-g_0$ vanishes along the core.
The change of form has size $O_c(\rho)$, bounded first derivative
even on the cutoff, and support of volume $O_c(\rho^4)$. Hence
its errors in $C^{0,\sigma}$ and $W^{1,p'}$ are respectively
$O_{c,\sigma}(\rho^{1-\sigma})$ and $O_{c,p'}(\rho^{4/p'})$,
by interpolation and integration.

By \cite[Theorem~A.1]{ABW} we may now multiply the form by a
function arbitrarily close to one in $C^\infty$ and equal to one off $V$
so that all orbits meeting $V$ are nondegenerate. The inserted
orbit persists with period below $2c$ by the implicit function
theorem on a transverse section. The new form therefore has a
least period $P<2c$, by the positive period floor and compactness.
Every minimizer lies in $W$, is simple and meets $V$. There are
only finitely many minimizing images, since accumulation would
contradict nondegeneracy at a limiting minimizer.

If several images tie, multiply the form by $1-s$ near one
whole image and leave it unchanged near the others, using a fixed
smooth cutoff supported in $W$. The selected period becomes
$(1-s)P$ with the same return map. For all sufficiently small
$s>0$ this is the unique minimizing image. Otherwise competitors
as $s\to0$ would converge along a subsequence to a minimizing
orbit, by the common positive period floor. Near each such image
the implicit function theorem gives only the indicated continuation
up to time shift. All orbits of period below $4c$ still lie in
$Q$, hence are contractible. Lemma~\ref{lem:fast} and
\eqref{eq:gap-radius} now put the resulting form in $\orb_T$.

Take $c_m\to0$. For each $m\ge2$ choose the tube radius and
then the smooth perturbations so that the total errors in
$C^{0,1-1/m}$ and $W^{1,m}$ are less than $1/m$. The constants
above may depend on $c_m$. On the fixed compact manifold,
comparison of exponents gives convergence in all the asserted
norms. The changes are supported in $\overline W\subset U$
and the least periods are below $2c_m$.
\end{proof}

\section{A pointed disk with a radial annulus}\label{sec:disk}

Write $\theta=r\alpha$ on $X=(0,\infty)\times Y$ and
$\omega=\dd\theta$. Use $\iota_{X_H}\omega=-\dd H$ and period-one
Hamiltonian time $t\in\T=\R/\Z$. We allow also an exact completion
obtained by replacing $r<r_*$ by a compact exact piece whose
primitive agrees with $\theta$ near the seam. In that case use
$\theta$ for the global primitive. All compact loop data and the
Lagrangian below lie in the cone portion $r>r_*$, with $r_*<1$.
Statements about $r\le1$ include the compact piece. A Hamiltonian
constant on the low end extends there by the same constant.

\begin{proposition}[A signed loop on one Lagrangian]\label{prop:disk}
Let $L\subset\{r\le1\}$ be a closed embedded Lagrangian with
$\int_\gamma\theta\in d\Z$ on every loop $\gamma$ in $L$, for
some $d>0$. Let $\Gamma_t^u$, $0\le u\le1$, be a smooth family of
based Hamiltonian loops with compactly supported generators $K_t^u$,
all supported in one compact set, with $\Gamma^0=\id$. Put
$K=K^1$. Suppose $B>d$ and
\begin{align}
  K_t^u&\le B \quad\text{everywhere},\label{eq:upper}\\
  \max_{t,\,r\le1} K_t&<d,\qquad
          \int_0^1\max_L K_t\,\dd t<0 .\label{eq:signed}
\end{align}
In the full cone take $0<r_0<1$ strictly below $L$ and the joint
support. Then $\alpha$ has a contractible traversal in $Y$ of
period at most $B/r_0$. In the exact completion it has a traversal
contractible in the completion with period in $[d,B]$.
\end{proposition}

The exact completion will be used only for the local assertion
of Proposition~\ref{prop:local}. The bound on a contracting
family in \eqref{eq:upper} is available for the explicit loop
of \S\ref{sec:box}.

\subsection{The domain and the energy identity}

Choose a compatible almost complex structure $J$ cylindrical on
the cone in the full-cone case and cylindrical outside a compact
set in the completion. Thus $J(r\partial_r)=R_\alpha$, $J$ preserves
$\xi$ and is independent of $\log r$ there. Write
$|\cdot|_J$ for the metric of $\omega(\cdot,J\cdot)$. On the unit
disk fix the boundary condition $x(\partial\mathbb D)\subset L$
and $x(1)=p$ for a fixed $p\in L$. Use the component of the
constant disk, with parametrization fixed. Its symplectic area
is zero. Every nonconstant $J$-holomorphic disk on $L$ has area
at least $d$ by Stokes' theorem.

Use coordinates $z=\exp(2\pi(s-it))$, $s\le0$, away from the
center. Since $j\partial_s=-\partial_t$, increasing $t$ runs
clockwise. On an annulus use
\begin{equation}\label{eq:floer}
 x_s=J(x)(x_t-X_{F_{s,t}}(x)),\qquad
 \cA_F(s)=\int_0^1\big(\theta(x_t)-F_{s,t}(x)\big)\,\dd t .
\end{equation}
For $s_0<s_1$ differentiation and integration give
\begin{equation}\label{eq:energy}
 E_{[s_0,s_1]}=\int_{s_0}^{s_1}\!\!\int_0^1|x_s|_J^2\,\dd t\,\dd s
  =\cA_F(s_0)-\cA_F(s_1)
       -\int_{s_0}^{s_1}\!\!\int_0^1(\partial_s F_{s,t})(x)\,\dd t\,\dd s .
\end{equation}
Indeed $\omega(x_s,x_t)-\dd_x F(x_s)=-|x_s|_J^2$.
The primitive integral on the outer circle is zero.

Fix an integer $N>2$ and set $s_0=-N-1$. On the core disk through
$s_0$ let $U_z=\Gamma_t^{u\chi(s)}$ with a cutoff $\chi$ equal
to zero near the center and one near $s_0$. Require
$v(z)=U_z^{-1}x(z)$ to be holomorphic for $U_z^*J$. Equivalently
subtract the variation of $U_z$ with its argument fixed from
$\dd x$ and require the resulting differential to be complex linear
into $J$. This agrees with \eqref{eq:floer} for $F=K^u$ near
the seam. The core energy is
\begin{equation}\label{eq:core}
             E_{\rm core}=\int v^*\omega=-\cA_{K^u}(s_0)\ge0 .
\end{equation}
In fact the map $(t,y)\mapsto(t,\Gamma_t^u y)$ pulls
$\theta-K_t^u\,\dd t$ back to $\theta+\dd P$, with
\[
 P(t,y)=\int_0^t
   \big(\theta(X_{K_\tau^u})-K_\tau^u\big)(\Gamma_\tau^u y)\,\dd\tau .
\]
This follows from Cartan's formula. The loop identity makes
$P(1,\cdot)$ constant and compact support makes that constant
zero. Thus the primitive is periodic. Stokes' theorem with the
clockwise coordinate gives \eqref{eq:core}.

On $[s_0,-N]$ set $F=(1-\zeta)K^u+\zeta G$, with $\zeta$ increasing
smoothly from zero to one and constant near the ends. On $[-N,0]$
use $F=G$. Denote the work of the first strip by
\[
 W=\int_{s_0}^{-N}\!\!\int_0^1
             \zeta'(s)(K_t^u-G_t)(x(s,t))\,\dd t\,\dd s .
\]
Equations \eqref{eq:energy} and \eqref{eq:core} give, for
$-N\le s\le0$,
\begin{equation}\label{eq:split}
 E_{\mathrm{in}}(s)=W-\cA_G(s),\qquad
 E_{[s,0]}=\cA_G(s)+\int_0^1G_t(x(0,t))\,\dd t .
\end{equation}
Here $E_{\mathrm{in}}(s)$ is the energy up to $s$, including the core. In particular the cost of the
core change of variables does not appear in the work.

\subsection{Lowering the outer constant}

Suppose the asserted orbit is absent. Choose
$0<b<d$ above the first maximum in \eqref{eq:signed}.
Choose $\varepsilon>0$ small enough that $K_t<b$ for
$r\le1+\varepsilon$. In the exact completion also require the
absence of filling-contractible periods in
$[d/(1+\varepsilon),B]$. This is possible since the period
spectrum in the chosen class is closed in compact positive
intervals. Indeed starting points and periods have converging
subsequences, and uniformly close loops are freely homotopic.

Let $\chi_+$ rise smoothly and monotonically from zero to one
between $1$ and $1+\varepsilon$, constant elsewhere. Use
\begin{equation}\label{eq:profile}
       H_q=h_q(r)=b+(B-b-q)\chi_+(r),
                  \qquad 0\le q\le B-b .
\end{equation}
In particular $H_0\ge K_t$ everywhere. The following three paths
are joined with flat reparametrizations, constant near the endpoints
of the full family.
\begin{enumerate}
\item Keep $u=1$ and move $G$ from $K$ to $H_0$ by convex combinations.
\item Keep $u=1$ and take $G=H_q$ as $q$ increases from zero to $B-b$.
\item Keep $G=H_{B-b}=b$ and decrease $u$ from one to zero.
\end{enumerate}
In the first stage $W\le0$, and the boundary integral in
\eqref{eq:split} is at most $b$. At the initial parameter the
total energy would be strictly negative by \eqref{eq:signed}.
In the second stage $K-H_q\le q$. On the transition and below
it this follows from $K<b$, and above it from $H_q=B-q$.
In the third stage $K^u-b\le B-b=q$. Consequently in the last
two stages
\begin{equation}\label{eq:trade}
           E\le b+q\le B,\qquad \cA_{H_q}(s)\le q,\qquad
           h_q(r)\le B-q .
\end{equation}
Here $E$ denotes the sum of the core and annular energies. At the
final parameter all Hamiltonian vector fields vanish, including
on the switch from zero to the spatial constant $b$. The only
solution is the constant disk.

\begin{lemma}\label{lem:slice}
Under the assumed absence of periods, for all sufficiently large
$N$ the energies $E_{[-1,0]}$ have a common upper bound strictly
less than $d$ throughout the deformation.
\end{lemma}
\begin{proof}
The first stage has total energy at most $b<d$. All solutions
stay below a fixed radial ceiling, since beyond the supports of
the fields they are holomorphic and $\log r$ is subharmonic.
Indeed, writing $x=(r,y)$ there, we have
$-\dd(\log r)\circ j=y^*\alpha$, so
$\Delta(\log r)\,\dd A=y^*\dd\alpha\ge0$ in conformal coordinates.
For the remaining stages suppose that $N\to\infty$ and a sequence
has $E_{[-1,0]}\ge d-o(1)$. Choose $s_*\in[-N,-N/2]$ with
\[
 \int_0^1|x_t-X_{H_q}|_J^2(s_*,t)\,\dd t\le 2B/N .
\]
By \eqref{eq:split} and \eqref{eq:trade} its action lies between
$d-b-o(1)$ and $q$. A slice missing the radial transition has
$X_{H_q}=0$ along it and action at most $-b+o(1)$. Here the dual
norm of $\theta$ is bounded below the ceiling, since on the
cylindrical end it equals $\sqrt r$.

Pass to a convergent subsequence of $q$ and start each circle at
a point of the transition. On a slightly larger closed annulus
the inverse Hamiltonian flows through time one have uniformly
bounded derivatives. Applying these flows to the slices gives
curves of length $O(N^{-1/2})$ up to any first exit. Since the
flows preserve radius, such an exit is impossible for large $N$.
The slices thus converge uniformly along a subsequence to a
one-periodic orbit of the limiting $H_q$. Their actions converge
as well, by replacing $x_t$ by $X_{H_q}$ in the primitive integral
with error $O(N^{-1/2})$. The circle bounds the inner disk before
passing to the limit, so the limiting orbit is contractible in
the relevant target.

At radius $r\in[1,1+\varepsilon]$ we have $X_{H_q}=h_q'(r)R_\alpha$.
With $P=h_q'(r)$ the limiting action is $rP-h_q(r)$. Hence
\[
                  d\le rP\le q+(B-q)=B .
\]
In particular $P$ is positive. In the exact completion this
contradicts the enlarged period gap, and on the full cone it
contradicts the absence of a contractible period at most $B/r_0$.
\end{proof}

\section{Compactness and the endpoint count}\label{sec:compact}

Fix one finite $N$ as in Lemma~\ref{lem:slice}. The argument
below concerns the unperturbed family at that length. In particular
the constants in ordinary elliptic estimates may depend on $N$.

\subsection{The lower end}

\begin{lemma}\label{lem:escape}
On the full cone, if the minimum radii of a sequence of solutions
tend to zero, then $\alpha$ has a contractible traversal in $Y$
of period at most $B/r_0$.
\end{lemma}
\begin{proof}
Write $x=(r,y)$ and $a=\log r$. Below $r_0$ the equations are
holomorphic in the original coordinates, including in the core.
Indeed every diffeomorphism used there equals the identity on this
region. At a regular level $R<r_0$ the preimage is a finite union
of interior circles. Orient it as the boundary of the sublevel.
For the oriented unit tangent $\tau=j\nabla a/|\nabla a|$ the
cylindrical equation gives
$\alpha(\dd y(\tau))=|\nabla a|$. Thus the total action
\[
 S(R)=\int_{\{r=R\}}y^*\alpha
      =\int_{\{r\le R\}}y^*\dd\alpha
\]
is nonnegative and nondecreasing. By Stokes' theorem again,
\begin{equation}\label{eq:stokes}
          R S(R)=\int_{\{r\le R\}}x^*\dd(r\alpha)\le E\le B .
\end{equation}
Comparing a fixed lower level with regular $R$ tending up to $r_0$
gives $S\le B/r_0$ throughout the regular lower levels.

Use the contact metric
$\alpha^2+\dd\alpha(\pi_\xi\cdot,J\pi_\xi\cdot)$, with $\pi_\xi$
projection along $R_\alpha$. On a level circle reparametrize $y$
by $\alpha(\dot y)=1$. Denote its time and error by $P$ and
\[
                    e=\int_0^P|\dot y-R_\alpha|^2\,\dd t .
\]
In arclength the error density is
$|\pi_\xi\dd y(\tau)|^2/|\nabla a|$. By the holomorphic equation
the numerator is the density of $y^*\dd\alpha$. The coarea
formula therefore bounds the integral over logarithmic heights
of the sum of the errors by
$\int_{\{r<r_0\}} y^*\dd\alpha\le B/r_0$.
Between the minimum and $r_0$ every regular level is nonempty,
since the boundary lies higher. The lengths of these intervals
in logarithmic height tend to infinity. We obtain circles with
$P\le B/r_0$ and $e\to0$.

Their lengths satisfy $\ell^2\le P(P+e)$. On a sufficiently
short loop one has $P\le C\ell^2$, by subtracting a constant
covector from $\alpha$ in a coordinate ball. Compactness makes
$C$ uniform. Thus $P$ cannot tend to zero. If $\varphi^t$ denotes
the Reeb flow, the length of $t\mapsto\varphi^{-t}y(t)$ is at
most $C'\sqrt{Pe}$. After extracting starting points and periods
and parametrizing on $[0,1]$, we obtain uniform convergence to
a closed Reeb trajectory of positive period. Each level circle
bounds a disk in the domain, and projection to $Y$ is defined on
that whole disk. Contractibility passes to the limit.
\end{proof}

\subsection{Bubbling and the fixed parametrization}

Under the contradiction hypothesis the images are now in one
compact set in either target. On the fixed disk the family of
equations has the form $\bar\partial_J x=\nu(z,x)$ with a smooth
inhomogeneous term depending smoothly on the parameter. The
ordinary Dirichlet energies are bounded. Indeed in a conformal
orthonormal frame $e_1,e_2=je_1$ one has
\[
 \tfrac12|\dd x|^2=\omega(\dd x(e_1),\dd x(e_2))
           +\tfrac12|\dd x(e_1)+J\dd x(e_2)|^2 .
\]
The first term integrates to zero, and the second is bounded
for the fixed family.

Suppose the derivatives become unbounded. Rescale at a maximum of
$|\dd x|$ by its reciprocal, using boundary charts if necessary.
The rescaled inhomogeneous terms tend to zero on compact sets.
The gradient bound after rescaling, the compact image and local
elliptic estimates up to a totally real boundary give a nonconstant
finite-area holomorphic plane or half-plane, according as the
rescaled boundary distance tends to infinity or stays bounded.
In the second case center the chart at the nearest boundary
point, keeping the gradient maximum at bounded rescaled distance.
The limiting derivative is nonzero at that location.

To apply the fixed-target convergence statement of
\cite[\S2.5]{FZ}, write $\nu_\lambda$ for the inhomogeneous
term at parameter $\lambda$. Extend the data slightly beyond
the disk and the parameter interval. With
$\bar\partial_Jx=(\dd x+J\dd x\,j)/2=\nu_\lambda$, lift the
graph to $(z,x(z),\lambda)$, viewing the constant real parameter
as a point of an extra complex line. At $(z,x,w)$ use the single
almost complex structure
\[
  (a,v,b)\longmapsto
  (ja,Jv-2J\nu_{\operatorname{Re}w}(a),\mathrm i b).
\]
The graph is holomorphic with totally real boundary condition
$\partial\mathbb D\times L\times\R$. On the compact range
the form $C\,\dd A\oplus\omega\oplus\dd A_{\C}$, with standard
area on the last factor, tames this structure for $C$ large,
since the mixed term is bounded by
$2\|\nu\|_\infty |a|\,|v|_J$. The rescaled gradients are uniformly
bounded, so there is no further concentration on compact sets.
The first and last components become constant in the limit.
The evaluation $x(1)=p$ restricts the solutions and imposes no
extra boundary equation.

Here the area contradiction can be seen directly. For a finite
energy plane or half-plane there are radii $R_j\to\infty$ at which
the lengths $\ell_j$ of the image circles or semicircles tend to
zero. Indeed Cauchy--Schwarz bounds the integral of the squared
length against $\dd R/R$ by a constant times the Dirichlet energy.
Since $\theta$ is bounded on the compact image, Stokes' theorem
gives zero area for the plane. For a half-plane close the diameter
image by an arc of $L$ of length tending to zero. Such arcs exist
by compact embeddedness of $L$. The primitive integral on the
closed loop belongs to $d\Z$, so the limiting area belongs to
$d\Z$ as well. A nonconstant half-plane has area at least $d$.

Every fixed compact half-disk of this rescaling eventually lies
in the last unit of the annulus. On that rescaled domain the
Hamiltonian vector field term tends to zero, and the integral
of $|x_s|_J^2$ in \eqref{eq:energy} converges to the holomorphic
area there. Exhaustion and Lemma~\ref{lem:slice} give area
strictly below $d$, a contradiction. Elliptic bootstrapping
therefore gives compactness of the solution set in the original
parametrization, with the point constraint and component retained.

\subsection{A local perturbation and parity}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:disk}]
Use $W^{1,p'}$ maps for $p'>2$ and an $L^{p'}$ equation.
The real Cauchy--Riemann boundary operator in the constant
component has index $\dim L=3$ before fixing the point, by the
disk index formula \cite[Theorem~5.5]{AkveldSalamon}. The
zeroth order forcing does not change it. Evaluation at the
specified boundary point removes three dimensions. At the final
constant solution the linear equation is the ordinary disk
operator with constant real boundary condition. It is onto with
kernel the constant real sections before imposing the point.
Thus the final solution is regular and isolated in its fibre.

For clarity we describe the perturbation near the compact
unperturbed solution set. At any interior parameter, smooth
sections supported away from the disk boundary are dense in the
target of the linearization. Choose finitely many which span its
cokernel and extend them to smooth inhomogeneous terms near the
solution graph, with a cutoff in the parameter. Openness of
surjectivity and compactness give one finite list that suffices
at all solutions. The endpoint intervals already have empty or
regular fibres and can be kept fixed.

With these coefficients adjoined the universal zero set is a
smooth finite-dimensional manifold near the compact set at
coefficient zero, by the implicit function theorem. Take a
relatively compact open neighborhood of that set in this
manifold. Its relative frontier is compact and its coefficient
projection misses zero. Choose a sufficiently small regular
value of the projection by Sard's theorem. Its fibre in the
neighborhood is a compact one-manifold, with boundary given by
the endpoint fibres. There is no initial solution and just the
final constant disk. A compact one-manifold cannot have exactly
one boundary point. This proves the proposition.
\end{proof}

\section{A strict test in a transverse chart}\label{sec:box}

We use the planar primitive and the turn convention of
\S\ref{sec:circle}. The constants below specify how much room
the displacement requires.

\subsection{Displacing a round disk}

\begin{lemma}\label{lem:planar}
Let $D_A=\{w\in\C:\pi|w|^2<A\}$. If $0<2A<B$, there is an
autonomous Hamiltonian compactly supported in $D_B$ whose
time-one map displaces $\overline D_A$ from itself.
\end{lemma}
\begin{proof}
Choose a smooth convex closed disk $E$ of area $A$ compactly
inside the left half of $D_B$, by rounding and shrinking. An
orientation preserving diffeomorphism $F$ supported in $D_B$
carries $\overline D_A$ to $E$. To obtain it, shrink the disk,
translate it to an interior point of $E$, and interpolate between
the two positive radial functions about that point. Extend the
boundary velocities to compactly supported vector fields and
integrate.

We use Moser's method \cite{Moser} for the area correction,
following \cite[\S7.2]{CdS}. For $\omega_0=\dd\lambda_0$, the compactly
supported form $F^*\omega_0-\omega_0$ has zero integral and
therefore has a compactly supported primitive $\mu$ on $D_B$.
Since the areas agree, $\int_{\partial D_A}\mu=0$. Subtract
the differential of a collar extension of a primitive of
$\mu|_{\partial D_A}$, so that $\mu$ vanishes on the tangent
of that circle. The flow $\psi_s$ of
\[
    \iota_{X_s}\big((1-s)\omega_0+sF^*\omega_0\big)=-\mu
\]
preserves $\overline D_A$ and makes $\Psi=F\circ\psi_1$ area
preserving. A radial Hamiltonian equal to $\pi|w|^2/2$ through
all radii of $E$ and zero near the rim of $D_B$ moves $E$ by a
half turn. Composing this Hamiltonian with $\Psi$ gives the
required displacement.
\end{proof}

\subsection{Three inequalities on the contact form}

In a neighborhood of a transverse circle write the form being
tested as
\[
 \beta=g(\phi,v,w)(\dd\phi+\lambda_0(v)+\lambda_0(w)),
 \qquad \phi\in\T,\qquad v,w\in\C .
\]
Put $p=\pi|v|^2$, $i=\pi|w|^2$. Choose $c>0$, $a=1/m$ with
$m\in\Z_{>0}$, and $0<\delta<1/100$. Define
\begin{equation}\label{eq:scales}
          J_*=c(1+2\delta),\qquad d=aJ_*,\qquad B=2.08d .
\end{equation}
Assume the chart contains a neighborhood of the closed box
$p\le3a$, $i\le100a$, for all phases. On this box require
\begin{equation}\label{eq:box}
\begin{aligned}
 g&>c(1+3\delta)      &&\text{on }p=i=a,\\
 g&<c(1+9\delta/2)    &&\text{everywhere},\\
 g&<c(1+\delta/2)     &&\text{if } |p/a-1|\ge1/10
                             \ \text{or } |i/a-1|\ge\delta/8 .
\end{aligned}
\end{equation}

\begin{proposition}\label{prop:box}
Under \eqref{eq:box}, $\beta$ has a contractible traversal in
$Y$ of period at most $13d/6$. The estimate uses no derivative
of $g$.
\end{proposition}

\begin{proof}
In the cone define
\[
 J=rg,\quad V=\sqrt J\,v,\quad W=\sqrt J\,w,\quad
 P=\pi|V|^2=Jp,\quad I=\pi|W|^2=Ji .
\]
In this chart $J$ denotes a real coordinate. The primitive
$r\beta$ equals $J\,\dd\phi+\lambda_0(V)+\lambda_0(W)$.
The torus $L=\{J=J_*,\ P=I=d\}$ is Lagrangian and lies strictly
below $r=1$. The primitive has periods $J_*,d,d$ on the three
coordinate circles. Since $J_*=md$, the arithmetic assumption of
Proposition~\ref{prop:disk} holds on all loops.

Take a smooth cutoff in $(\phi,J,V)$ compactly supported in
\[
              d/2<P<2d,\qquad 1+\delta<J/c<1+6\delta ,
\]
equal to one near the smaller closed box
\[
      3d/4\le P\le5d/4,\qquad 1+3\delta/2\le J/c\le1+5\delta .
\]
With $I\le B$ the larger closed product is inside $p<3a$,
$i<100a$, as follows by dividing by $J$. At any point of this
product with $r\le1$, we have $J\le g$. By \eqref{eq:box},
\[
  |p/a-1|<1/10,\quad |i/a-1|<\delta/8,\quad J/c<1+9\delta/2 .
\]
In particular $3d/4<P<5d/4$ and
\[
 \frac I d<
 (1+\delta/8)\frac{1+9\delta/2}{1+2\delta}<1.03 .
\]
If also $I\ge d$, then
\[
          J/c\ge\frac{1+2\delta}{1+\delta/8}>1+3\delta/2 .
\]
Thus every point with $r\le1$ and $I\ge d$ in the product is
in the region where the cutoff is identically one.

Multiply the Hamiltonian of Lemma~\ref{lem:planar} for
$A=1.03d$ and $B=2.08d$ in the $W$-plane by this cutoff. Write
$D_u$ for its time-$u$ map and $\mathcal R_t$ for rotation in
the $W$-plane through $t$ turns. Use the commutator
\[
        \Gamma_t^u=\mathcal R_tD_u\mathcal R_{-t}D_u^{-1}.
\]
It is the identity near the rim of the product and extends by
the identity. Indeed the product is rotation invariant and
$D_u$ has compact support there. Its generator, extended by
zero, is
\begin{equation}\label{eq:comm}
         K_t^u=I-I\circ D_u^{-1}\circ\mathcal R_{-t}.
\end{equation}
This follows by differentiation, since $I$ generates the rotation.
The family consists of based loops and $\Gamma^0=\id$.

The inequality $K_t^u\le B$ follows immediately. At $u=1$ and
$r\le1$, points in the product with $I\ge d$ have $I<A$ and
the cutoff is constant one near their passive coordinates.
These coordinates remain fixed under the Hamiltonian flow, so
the entire inverse planar trajectory is uncut. The inverse
image of the rotated point has action greater than $A$, since
$D_1$ displaces the closed planar disk on this region. Thus
$K_t^1<0$ at these points, including the whole marked torus.
At the remaining points in the product with $r\le1$ we have
$K_t^1\le I<d$. Compact support and continuity give the strict
uniform inequalities in \eqref{eq:signed}.

Finally, throughout the product and on $L$,
\[
            r=\frac Jg\ge\frac{1+\delta}{1+9\delta/2}
                         >\frac{24}{25}.
\]
This estimate concerns the entire support, regardless of changes
in $g$ under rotation. Apply Proposition~\ref{prop:disk} with
$r_0=24/25$ to obtain $B/r_0=13d/6$.
\end{proof}

\section{Installing the test in a prescribed open set}\label{sec:install}

\subsection{The two changes of coefficient}

\begin{proof}[Second proof of Theorem~\ref{thm:main}]
Fix a chart and parameters as in Proposition~\ref{prop:box}
with $13d/6<T$. The inequalities \eqref{eq:box} are strict on
compact sets and the coefficient varies continuously in the
uniform topology for forms defining $\xi$. Hence every form
passing this test belongs to $\orb_T$.

Given $\alpha$ and $U$, choose the chart of \S\ref{sec:circle}
in $U$, keeping $c$ fixed throughout the construction.
Take $a=1/m$ tending to zero and $\delta=\exp(-1/a)$. Then
$d=ac(1+2\delta)$ tends to zero. The test box and the slightly
larger box $p\le4a$, $i\le110a$ lie in the fixed chart for
large $m$. Let $\kappa$ be a smooth cutoff in the two scaled
variables $p/a,i/a$, equal to one on the test box and supported
in the interior of the larger one, with values in $[0,1]$.
First replace $g_0$ by
\[
             g_1=g_0+\kappa(p/a,i/a)(c-g_0).
\]
On the support, $|c-g_0|=O(\sqrt a)$ and the cutoff derivative
is $O(a^{-1/2})$. The difference has bounded first derivative
and support volume $O(a^2)$ in the four real transverse coordinates
and the circle coordinate together. Thus for $0<\sigma<1$ and
$1\le p'<\infty$,
\begin{equation}\label{eq:first}
 \|g_1-g_0\|_{C^{0,\sigma}}\le C_\sigma a^{(1-\sigma)/2},
 \qquad \|\dd(g_1-g_0)\|_{L^{p'}}\le C_{p'}a^{2/p'} .
\end{equation}
The first bound uses
$[u]_\sigma\le (2\|u\|_\infty)^{1-\sigma}
\operatorname{Lip}(u)^\sigma$.

Choose smooth functions $\chi_1,\chi_2$ with values in $[0,1]$,
equal to one near zero and supported respectively in
$(-1/10,1/10)$ and $(-1/8,1/8)$. On the constant part put
\[
        g_2=g_1+4c\delta\,\chi_1(p/a-1)
                           \chi_2\big((i/a-1)/\delta\big).
\]
At $p=i=a$ this equals $c(1+4\delta)$, and off the indicated
narrow region it equals $c$ throughout the test box. All three
inequalities in \eqref{eq:box} hold.

The second difference has size $O(\delta)$, derivative
$O(a^{-1/2})$ and support volume $O(a^2\delta)$. Indeed the planar
area intervals have lengths $O(a)$ and $O(a\delta)$, and the
factor $\delta$ in the height compensates the inverse $\delta$
from differentiating the second cutoff. Hence
\begin{align}
 \|g_2-g_1\|_{C^{0,\sigma}}
      &\le C_\sigma\delta^{1-\sigma}a^{-\sigma/2},\label{eq:second}\\
 \|\dd(g_2-g_1)\|_{L^{p'}}
      &\le C_{p'}a^{-1/2}(a^2\delta)^{1/p'} .\label{eq:gradient}
\end{align}
These bounds tend to zero for every fixed exponent in the
stated ranges. The $L^{p'}$ bounds on the functions follow
already from uniform convergence.

Use the form with coefficient $g_2$ and extend by $\alpha$
outside the chart. The estimates transfer to the forms in a
fixed smooth atlas since the coordinates and the one-form they
multiply are fixed. This proves all assertions for the same
sequence.
\end{proof}

\paragraph{A direct check at the center.}
For $g_2$ one can see a short orbit without the disk argument.
More generally suppose $g$ in \eqref{eq:box} is invariant under
rotation of $w$. If $X$ generates one turn per unit time, maximize
$H=\beta(X)=ig$ over all phases and the rectangle
$|p/a-1|\le1/10$, $|i/a-1|\le\delta/8$. On its boundary,
\[
 H<ac(1+\delta/8)(1+\delta/2)<ac(1+3\delta),
\]
whereas $H$ exceeds the last value at $p=i=a$. The maximum
is interior. By invariance the entire rotation circle through
a maximum consists of critical points. There
$\iota_X\dd\beta=-\dd H=0$, so $R_\beta=X/H$. Its period satisfies
\[
 d<H<ac(1+\delta/8)(1+9\delta/2)<1.03d .
\]
The circle bounds a disk obtained by shrinking $w$. Arbitrarily
small uniform perturbations can destroy this symmetry. All
sufficiently small ones preserve the three strict inequalities.

\subsection{When the orbit must meet the change}

If the form is prescribed only on the small test box, the orbit of
Proposition~\ref{prop:box} may be elsewhere. A fixed outer
collar gives more information.

\begin{proposition}[A local period interval]\label{prop:local}
Let $Q=(-l_-,l_+)\times B^4$ be a bounded strict flow box with
form $\alpha_0=\dd z+\lambda_0$ in its longitudinal and transverse
coordinates. Let $F>0$ be smooth and equal to one off a compact
subset of $Q$. Suppose $F\alpha_0$ satisfies \eqref{eq:box} in
a chart with the whole test box compactly inside $Q$. Then
there is a closed trajectory entirely inside $Q$ with period in
$[d,2.08d]$. In particular one may install finitely many tests in
disjoint such boxes and obtain that many geometrically distinct
simple contractible orbits of period less than $T$ at the
constructed form, with the same approximation estimates.
\end{proposition}
\begin{proof}
Lengthen the box at the top by more than $B=2.08d$, extending
$F$ by one. Embed the enlarged box strictly into a sufficiently
large constant multiple $\Lambda\alpha_{\rm flat}$ of the flat
unit cosphere of $\T^3$. Indeed in a strict Darboux chart for
$\alpha_{\rm flat}$ precompose by
$(z,v)\mapsto(z/\Lambda,v/\sqrt\Lambda)$.
Copy $F$ to this box and extend by one.

The resulting form is induced by the cotangent primitive on a
positive radial graph. A smaller homothetic copy of its compact
cotangent domain supplies an exact lower piece below the entire
compact experiment. The angular chart, the torus and the loop
of Proposition~\ref{prop:box} transplant without change. The
arithmetic condition on all loops of the torus is unchanged.
The exact-completion case of Proposition~\ref{prop:disk} gives
a trajectory contractible in the cotangent bundle, with period
in $[d,B]$.

The trajectory must meet $\supp(F-1)$. Off this closed set the
flow in flat unit cosphere coordinates is
$(q,p)\mapsto(q+tp/\Lambda,p)$ with $|p|=1$. A closed orbit
there has nonzero lattice displacement in the base, contradicting
contractibility. From the support any forward exit from the
original box must be through the top, since the flow is vertical
near its boundary. The added segment alone would take longer than
$B$. This gives the trajectory in $Q$. Its simple root is
contractible there. Repeat in disjoint boxes and add the finitely
many norm estimates for the last assertion.
\end{proof}

\section{Varying the contact structure}\label{sec:gray}

\begin{proof}[Proof of Corollary~\ref{cor:nearby}]
Choose $g\alpha\in\orb_T$ by Theorem~\ref{thm:main} with the
required approximation and support. Fix $\epsilon>0$ so that
the $d_0$-ball of radius $3\epsilon$ about $g\alpha$ lies in
$\orb_T$. The positive transverse field $R_\alpha$ gives the
normalization $\lambda_\eta$ for all nearby cooriented plane
fields. For $\eta$ sufficiently $C^1$-close, the path
$\lambda_s=\alpha+s(\lambda_\eta-\alpha)$ is contact by
compactness. Set $\Delta=\lambda_\eta-\alpha$.

In the proof of Gray stability \cite{Gray} given in
\cite[Theorem~2.20]{Geiges} one takes
$X_s\in\ker\lambda_s$ determined by
\[
    \left.\iota_{X_s}\dd\lambda_s\right|_{\ker\lambda_s}
                   =-\left.\Delta\right|_{\ker\lambda_s}.
\]
The flow $\Phi_s$ satisfies
$\Phi_s^*\lambda_s=e^{h_s}\alpha$, where
$\partial_s h_s=\Delta(R_{\lambda_s})\circ\Phi_s$ and $h_0=0$.
The inverses of the restricted two-forms and the lengths of
the Reeb fields are uniformly bounded on a small $C^1$
neighborhood. Thus for $\Phi=\Phi_1$ and $h=h_1$ we have
\[
        \sup_y\operatorname{dist}(\Phi(y),y)+\|h\|_\infty
                                      \le C\|\Delta\|_\infty .
\]
The pullback of $f\lambda_\eta$ is $(f\circ\Phi)e^h\alpha$.
Consequently
\[
 d_0\big(\Phi^*(f\lambda_\eta),g\alpha\big)
  \le \|\log(f/g)\|_\infty+
         \|(\log g)\circ\Phi-\log g\|_\infty+\|h\|_\infty .
\]
Shrink the neighborhood so that each of the last two terms is
less than $\epsilon$. Only the fixed center $g$ enters the
modulus of continuity. Now \eqref{eq:product} follows by pushing
the orbit forward. This preserves its period and contractibility.
A strong filling for $\xi$ gives one for $\eta$ by composing
the boundary identification with $\Phi$.
\end{proof}

\begin{remark}[Distinct nearby plane fields]
The neighborhood contains structures different from $\xi$ in
every smooth neighborhood of $\xi$. For example, in strict
coordinates pull back $\alpha$ by the time-$s$ flow of
$\chi\,\partial_z$ for a compactly supported smooth function
$\chi$ with nonzero horizontal differential at a point.
The derivative of the form there is $\dd\chi$ at $s=0$, so the
kernel changes. These pullbacks tend smoothly to $\alpha$.
One can support the isotopy away from a smaller box used in
Proposition~\ref{prop:local}.
\end{remark}

\begin{corollary}\label{cor:sequence}
Given $(Y,\xi,\alpha)$ as above and a sequence of positive
numbers $T_m\downarrow0$ indexed by $m\ge2$, there
are pairwise distinct contact structures $\eta_m\to\xi$ in
$C^\infty$ and defining forms $\gamma_m=g_m\lambda_{\eta_m}$
converging to $\alpha$ in the norms of Theorem~\ref{thm:main}.
For each $m$ there is a product of a $C^1$ neighborhood of
$\eta_m$ and a uniform neighborhood of $g_m$ on which every
$f\lambda_\eta$ admits a contractible traversal of period less
than $T_m$.
\end{corollary}
\begin{proof}
For each $m\ge2$ choose $g_m\alpha\in\orb_{T_m}$ by
Theorem~\ref{thm:main} with errors less than $1/m$ in
$C^{0,1-1/m}$ and $W^{1,m}$. Apply the proof of
Corollary~\ref{cor:nearby} at this center and bound. Inside
the resulting neighborhood of $\xi$ choose distinct $\eta_m$
as in the remark, close enough to have
$\|\lambda_{\eta_m}-\alpha\|_{C^m}<1/m$ and
$\|g_m(\lambda_{\eta_m}-\alpha)\|_{C^1}<1/m$.
This is possible since $g_m$ is fixed at this step.
The two estimates and comparison of exponents give the claimed
convergence. The product neighborhood ensures the period bound,
with no requirement that the same trajectory persist.
\end{proof}

\clearpage
\section{The limits of approximation}\label{sec:limits}

\begin{proposition}\label{prop:floor}
Every smooth contact form on a closed manifold has a $C^1$
neighborhood with a common positive lower bound on periods.
For a fixed $T>0$ the forms carrying a traversal of period
less than $T$ are not dense in $C^{0,1}$ or $W^{1,\infty}$
among smooth supporting forms.
\end{proposition}
\begin{proof}
The Reeb equations depend continuously on the first jet of
the contact form. In finitely many flow boxes choose smaller
boxes still covering the manifold. For all sufficiently close
fields the flow coordinate increases at a uniform positive rate
in each larger box. A uniform speed bound gives a common positive
time before any trajectory starting in a smaller box can leave
the larger one. No orbit can close in that time.

Scale the initial form by a large constant to put its period
floor strictly above $T$. A sequence converging in $C^1$ with
periods at most $T$ would then yield a limiting period in
$(0,T]$, by the common lower bound, convergence of starting
points along a subsequence and the integral equation for the
flows. For smooth multipliers the Lipschitz and $W^{1,\infty}$
norms control the $C^1$ norm. This proves the claimed failure
of density at both endpoints.
\end{proof}

In particular the intersection of the open dense sets
$\orb_{1/n}$ is empty. The space of smooth positive multipliers
in the uniform topology is not a Baire space. There is no
corresponding conclusion about a residual set in the smooth
topology. Even a single sequence with bounded periods and
$C^1$ convergence of the forms would already give a period
of the limiting form.

Finally, Gray stability transfers the assertion that \emph{every}
positive defining form has a closed orbit in either direction
between $\xi$ and any sufficiently smoothly close $\eta$.
Corollary~\ref{cor:nearby} supplies a common open set of
multipliers. It does not show that this set contains the
constant one. Thus the argument leaves open the existence of
an orbit for an arbitrary prescribed form on a strongly fillable
contact five-manifold.

\paragraph{A fixed form outside the open sets.}
Consider the flat unit cosphere of $\T^3$. Its standard
contact form is exactly fillable and every positive periodic
trajectory projects to a nonconstant closed flat geodesic.
Consequently it has no contractible traversal in the boundary
or in the cotangent filling. Nevertheless every uniform
neighborhood of this form contains an open set of forms with
a contractible traversal of period less than $T$, for each
$T>0$. This example separates the two questions even when
the original form has many noncontractible orbits. It also
explains the usefulness of the flat cosphere in
Proposition~\ref{prop:local}. A contractible trajectory there
detects a change in the flow.

\paragraph{The size of the uniform ball.}
For the explicit coefficient $g_2$ in \S\ref{sec:install} the
three strict tests have margins at least $c\delta/2$ on the
test box. There $g_2\le c(1+4\delta)$. Hence the $d_0$-ball of
radius $\delta/4$ about the constructed form still satisfies
\eqref{eq:box}, since
$(1+4\delta)(e^{\delta/4}-1)<\delta/2$ for
$0<\delta<1/100$. This certified radius tends to zero. On the
central circle the flattening costs nothing, but on a transverse
radius of order $\sqrt a$ the original coefficient $1/q$ can
differ from $c$ by order $\sqrt a$. The constructed ball can
therefore miss the starting form by much more than its radius.

\clearpage
\section*{AI usage}\label{sec:ai}

\paragraph{Scope and human direction.}
This account covers the recorded work from 25 November through
17 December 2026, including the preparation and revision of this
paper. Wolfgang Schmaltz posed the question in dimension five,
directed the investigation of strongly fillable boundaries and
requested separate adversarial reviews of the arguments. He
selected the density result for this paper and called attention
to the distinction between smooth convergence of contact
structures and convergence of the forms defining them.

\paragraph{Research and drafting.}
OpenAI Codex agents participated in the mathematical search,
developed proofs and examples, located and compared literature,
and drafted the manuscript, including its mathematical arguments.
Early investigations concerned the comparison of isolated periods
under changes of contact form, the construction of reference
forms with a short orbit and the closing of near returns. The
subsequent work on cancellation led to the use of a marked
Lagrangian, a Hamiltonian loop and a long annulus on one disk.
Codex agents developed the estimates at both ends of the
symplectization and the strict inequalities for the product torus.

For this paper Codex compared the approaches by isolated periods
and by disks, wrote out the proof in the full symplectization
and derived the quantitative estimate in Gray's argument.
In particular, Codex used a decreasing outer constant in
\eqref{eq:profile} and applied Stokes' theorem to the entire
lower sublevel in \eqref{eq:stokes}. Together these give the
period bound $13d/6$ in Proposition~\ref{prop:box}. Codex also
gave the direct exclusion of bubbles by primitive integrals
and the obstruction at the Lipschitz and $W^{1,\infty}$ endpoints.

\paragraph{Checks and limitations.}
Separate AI agents examined signs in the energy identities,
compactness of the disk family and the size of the planar
displacement. One such review supplied the displacement supported
in a disk of area $2.08d$. Further readings addressed the modified deformation,
the sublevel estimate, the chart constants, the topology of the
corollary and the written proof. They led to more explicit
arguments for the graph equation, constancy of the passive
coordinates during displacement and the choice of a common
uniform ball. During revision, agents also checked which parts
of the proof required outside results. Codex wrote and ran
finite checks of the energy identities and numerical inequalities,
checked citations and built the PDF. For the historical account
in the Context section, Codex identified sources used in the
earlier investigations, checked references against public texts
and drafted the discussion of their bearing on this proof.

During a further adversarial review, Codex identified the bearing
of Kerman's fast-orbit construction and derived the first proof
of Theorem~\ref{thm:main} from his rigid constellation theorem
and the local nondegeneracy theorem of Albers, Bramham and Wendl.
Agents checked the choice of a shortest orbit, the treatment of
ties and the simultaneous approximation estimates. Codex also
gave the rotation argument for the explicit centers and the
fixed-target formulation of graph convergence, and revised the
account of what each proof establishes.

These checks concern particular arguments, versions and finite
calculations. They cannot certify the analytic proof. AI agents
can share assumptions and errors. The available record does not
give a complete model-by-model log, prompt history, token counts
or attribution of every idea. The separate AI readings do not
constitute external mathematical review. Such review is pending.

\end{document}